\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The absorption time of a card shuffling process of Lewis and Rai}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\EE}{\mathrm E}
\newcommand{\PP}{\mathrm P}
\newcommand{\Hh}{H^{(2)}}
\newcommand{\file}[1]{\texttt{#1}}

\title[The absorption time of a card shuffling process]{The absorption time of a card shuffling process of Lewis and Rai}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Lewis and Rai studied the following process on a deck of $n$ red and $n$ black cards. If the top card and the bottom
card have different colors, the top card goes to the bottom. If they have the same color, the top card is inserted at
a uniformly random place. They conjectured that for every starting deck the expected number of moves until the colors
alternate is at most $Cn^2+o(n^2)$ with an absolute constant $C\le2$, and proved an upper bound of order $n^2\log n$.
We find the expected number of moves for every starting deck up to $O(n\log n)$. Its largest value and its average over
all decks are both equal to $\frac{\pi^2}6n^2+O(n\log n)$. So the conjecture is true, and $\pi^2/6$ is the best constant. The
proof follows one number, the sum of the positions of all pairs of neighbors of the same color, which falls by a fixed
amount in every deterministic move. It also gives the limit law of the number of moves and, for $m$ red and $n>m$ black
cards, the expected time until no two red cards are neighbors, a question of Lewis and Rai.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The process}

Take a deck of $n$ red and $n$ black cards, and write it as a word $c_1c_2\cdots c_{2n}$ with $n$ letters $0$ for the red
cards and $n$ letters $1$ for the black ones. The card $c_1$ is on top of the deck, and $c_{2n}$ is at the bottom. Lewis
and Rai \cite{LR} introduced the following process. If $c_1\ne c_{2n}$, the top card goes to the bottom, and the new deck is
$c_2c_3\cdots c_{2n}c_1$. This is a \emph{d-move} (d for deterministic). If $c_1=c_{2n}$, the top card is taken out and becomes
the $j$-th card of the new deck $c_2\cdots c_j\,c_1\,c_{j+1}\cdots c_{2n}$, where the place $j$ is uniformly distributed on
$\{1,2,\dots,2n\}$ and independent of everything before. This is an \emph{r-move} (r for random). For $j=1$ the deck does not
change, and for $j=2n$ the top card goes to the bottom.

In the two decks $0101\cdots01$ and $1010\cdots10$ the colors alternate. They admit only d-moves, which lead from one of them
to the other. From every other deck the process reaches one of these two with probability $1$ \cite[Corollary 2.4]{LR}. Let
$\lambda_D$ be the expected number of moves from the deck $D$ until this happens.

Place the deck on a circle, such that the top card follows the bottom card. The \emph{tier} of the deck \cite[Section 2]{LR}
is the number of pairs of neighbors on this circle that are both red. If the red cards form $b$ blocks on the circle, then
so do the black cards, and there are $n-b$ pairs of red neighbors and just as many pairs of black neighbors. So the two
colors play the same role, and the tier is one of the numbers $0,1,\dots,n-1$. Tier $0$ consists of the two decks with
alternating colors, and the deck $0^n1^n$ is in tier $n-1$.

\subsection{The question}

For $K\ge0$ let $H_K=\sum_{k=1}^K\frac1k$ and $\Hh_K=\sum_{k=1}^K\frac1{k^2}$. Empty sums are $0$. Lewis and Rai proved, in
a slightly sharper form, that
\[
  n^2+2nH_K-\tfrac43n\;\le\;\lambda_D\;\le\;(2H_K-1)n^2-\bigl(K-\tfrac{14}3\bigr)n
\]
for every deck $D$ in a tier $K\ge1$ \cite[Theorem 4.6 and Corollary 5.5]{LR}. In the high tiers the lower bound has the
order $n^2$ and the upper bound the order $n^2\log n$. For tier $1$ they found an exact formula \cite[Corollary 3.6]{LR}.
They also showed that the expected number of r-moves is exactly $2nH_K$ \cite[Theorem 6.2]{LR}, so for large $n$ nearly all
moves are d-moves. Exact values for $n\le7$ and simulations for $n=26$ led them to the following conjecture.

\begin{conjecture}[Lewis and Rai {\cite[Conjecture 6.1]{LR}}]\label{conj}
There is an absolute constant $C\le2$ with $\max_D\lambda_D\le Cn^2+o(n^2)$ as $n\to\infty$, where $D$ runs through all
decks with $n$ red and $n$ black cards.
\end{conjecture}

The numbers of theorems, sections and tables of \cite{LR} are those of the arXiv version. The published version has another
title. Conjecture 6.1 is unchanged there (p.~628), and the numbers in Section 6 are the same. The upper bound is Corollary 5.6
there.

\subsection{The results}

\begin{theorem}\label{thm:main}
Let $D$ be a deck with $n$ red and $n$ black cards in tier $K$. Then
\[
  \Bigl(n^2+\frac n2\Bigr)\Hh_K-2nH_K\;\le\;\lambda_D\;\le\;\Bigl(n^2+\frac n2\Bigr)\Hh_K+4nH_K .
\]
\end{theorem}

\begin{corollary}\label{cor:max}
The largest value of $\lambda_D$ and the average of $\lambda_D$ over all decks with $n$ red and $n$ black cards are both
equal to $\frac{\pi^2}6n^2+O(n\log n)$. In particular, Conjecture~\ref{conj} is true with $C=\frac{\pi^2}6=1.6449\dots$ and
with no smaller constant.
\end{corollary}

Section~\ref{sec:law} shows that the number of moves from the deck $0^n1^n$, divided by $n^2$, converges in distribution to
$\sum_{k\ge1}X_k/k^2$ with independent exponential random variables $X_k$ of mean $1$. So this number is not concentrated near
its mean. Section~\ref{sec:unbalanced} treats decks with more black than red cards, a question from
\cite[Section 6.3]{LR}.

\subsection{The idea}

We number the $2n$ gaps between neighbors on the circle by $0,1,\dots,2n-1$, beginning with the gap between the bottom and
the top card. Let $s$ be the sum of the numbers of those gaps whose two cards have the same color. In tier $k$ there are
$2k$ such gaps. A d-move does not change the order of the cards on the circle. It only moves the cut between bottom and top
on by one card, so $s$ falls by exactly $2k$. In an r-move one of the $2k$ gaps goes from the cut to a random place, which
raises $s$ by about $n$ on average. Such a move leads to tier $k-1$ with probability $k/(2n)$. So there are about $2n/k$
r-moves in tier $k$. They raise $s$ by about $2n^2/k$, and it takes about $(2n^2/k)/(2k)=n^2/k^2$ d-moves to bring $s$ down
again. The sum over $k$ is the main term in Theorem~\ref{thm:main}.

\section{Doubles and their positions}\label{sec:doubles}

Let $D=c_1c_2\cdots c_{2n}$ be a deck. For $1\le i\le2n-1$ let \emph{gap $i$} be the gap between $c_i$ and $c_{i+1}$, and let
\emph{gap $0$}, the \emph{cut}, be the gap between $c_{2n}$ and $c_1$ on the circle. A gap is a \emph{double} if its two
cards have the same color, and this is the color of the double. A deck in tier $k$ has $k$ red and $k$ black doubles. Let
$s(D)$ be the sum of the numbers of all doubles of $D$. So $0\le s(D)\le2k(2n-1)$ in tier $k$. The next move is an r-move if
gap $0$ is a double, and a d-move otherwise. Figure~\ref{fig:circle} shows an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.75,
    rc/.style={circle,draw=black,fill=white,minimum size=11pt,inner sep=0pt},
    bc/.style={circle,draw=black,fill=black,minimum size=11pt,inner sep=0pt}]
  \begin{scope}
    \node[rc] (a1) at (67.5:1.5) {};
    \node[bc] (a2) at (22.5:1.5) {};
    \node[bc] (a3) at (-22.5:1.5) {};
    \node[rc] (a4) at (-67.5:1.5) {};
    \node[bc] (a5) at (-112.5:1.5) {};
    \node[bc] (a6) at (-157.5:1.5) {};
    \node[rc] (a7) at (157.5:1.5) {};
    \node[rc] (a8) at (112.5:1.5) {};
    \draw (a1)--(a2) (a3)--(a4) (a4)--(a5) (a6)--(a7);
    \draw[line width=2.4pt] (a8)--(a1) (a2)--(a3) (a5)--(a6) (a7)--(a8);
    \draw[dashed] (90:1.2)--(90:2.25);
    \foreach \i in {0,1,2,3,4,5,6,7} \node at (90-45*\i:0.98) {\small $\i$};
    \node at (62:2.0) {\small top};
    \node at (120:2.1) {\small bottom};
  \end{scope}
  \draw[->] (2.6,0)--(4.4,0);
  \node at (3.5,0.32) {\small $j=5$};
  \begin{scope}[shift={(7,0)}]
    \node[bc] (d1) at (67.5:1.5) {};
    \node[bc] (d2) at (22.5:1.5) {};
    \node[rc] (d3) at (-22.5:1.5) {};
    \node[bc] (d4) at (-67.5:1.5) {};
    \node[rc] (d5) at (-112.5:1.5) {};
    \node[bc] (d6) at (-157.5:1.5) {};
    \node[rc] (d7) at (157.5:1.5) {};
    \node[rc] (d8) at (112.5:1.5) {};
    \draw (d8)--(d1) (d2)--(d3) (d3)--(d4) (d4)--(d5) (d5)--(d6) (d6)--(d7);
    \draw[line width=2.4pt] (d1)--(d2) (d7)--(d8);
    \draw[dashed] (90:1.2)--(90:2.25);
    \foreach \i in {0,1,2,3,4,5,6,7} \node at (90-45*\i:0.98) {\small $\i$};
    \node at (62:2.0) {\small top};
    \node at (120:2.1) {\small bottom};
  \end{scope}
\end{tikzpicture}
\caption{Left: the deck $01101100$ in tier $2$. The red cards are white, the dashed line is the cut, and the thick lines are
the doubles, so $s=0+2+5+7=14$. Right: the deck $11010100$ in tier $1$ after the r-move with $j=5$, with $s=1+7=8$.}
\label{fig:circle}
\end{figure}

\begin{lemma}\label{lem:d}
A d-move from a deck $D$ in tier $k$ leads to a deck $D'$ in tier $k$ with $s(D')=s(D)-2k$.
\end{lemma}

\begin{proof}
For $1\le i\le2n-1$ gap $i$ of $D$ becomes gap $i-1$ of $D'$, and gap $0$, which is not a double, becomes gap $2n-1$. So the
doubles stay the same, and the number of each of them falls by $1$.
\end{proof}

\begin{lemma}\label{lem:r}
Let $D$ be a deck in tier $k$ with $c_1=c_{2n}$, and let $D'$ be the deck after the r-move with the place $j$. Let $e$ be the
number of doubles of $D$ among the gaps $1,2,\dots,j-1$. Then $0\le e\le2k-1$.
\begin{enumerate}
\item[(a)] If gap $j$ of $D$ is a double and its color is not the color of $c_1$, then $D'$ is in tier $k-1$, and
$s(D')=s(D)-e-j$. This is the case for exactly $k$ of the $2n$ places $j$.
\item[(b)] For all other places $j$, also for $j=2n$, the deck $D'$ is in tier $k$, and $s(D')=s(D)-e+P$ with $P=j-1$ or
$P=j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $c$ be the color of $c_1$ and $c_{2n}$. Gap $0$ is a double of color $c$. So at most $2k-1$ doubles lie at other gaps, and
among them are all $k$ doubles of the other color. This gives the bound for $e$ and the number of places in (a). It remains
to compare $D'$ with $D$.

\emph{The places $j=1$ and $j=2n$.} For $j=1$ the deck does not change. Gap $1$ lies beside $c_1$, so it is not a double of the
other color. This is (b) with $e=0$ and $P=0=j-1$. For $j=2n$ the top card goes to the bottom. As in Lemma~\ref{lem:d}, gap
$i$ becomes gap $i-1$ for $1\le i\le2n-1$. So the numbers of $e=2k-1$ doubles fall by $1$, and the double at gap $0$ comes to
gap $2n-1$. This is (b) with $P=2n-1=j-1$.

\emph{The places $2\le j\le2n-1$.} Now $D'=c_2\cdots c_j\,c_1\,c_{j+1}\cdots c_{2n}$. The gap between $c_i$ and $c_{i+1}$ has the
number $i$ in $D$ and the number $i-1$ in $D'$ if $2\le i\le j-1$, and it has the number $i$ in both decks if
$j+1\le i\le2n-1$. One of these two ranges is empty if $j=2$ or $j=2n-1$. Gap $1$ of $D$ lies between $c_1$ and $c_2$, and gap $0$
of $D'$ lies between $c_{2n}$ and $c_2$. Since $c_1$ and $c_{2n}$ both have color $c$, either both of these gaps are doubles of
color $c$ or none of them is a double. So the $e$ doubles of $D$ at the gaps $1,\dots,j-1$ become doubles of $D'$ of the same
colors, with numbers that are smaller by $1$, and the doubles beyond gap $j$ keep their numbers. What is left are the gaps $0$
and $j$ of $D$ and the gaps $j-1$ and $j$ of $D'$. In $D$, gap $0$ is a double of color $c$, and gap $j$ lies between $c_j$ and
$c_{j+1}$. In $D'$, the gaps $j-1$ and $j$ lie on the two sides of $c_1$, next to $c_j$ and to $c_{j+1}$.
\begin{itemize}
\item If neither $c_j$ nor $c_{j+1}$ has color $c$, then gap $j$ of $D$ is a double of the other color, and the gaps $j-1$
and $j$ of $D'$ are not doubles. So one double of each color is lost, and their numbers are $0$ and $j$. This is (a).
\item If exactly one of $c_j$ and $c_{j+1}$ has color $c$, then gap $j$ of $D$ is not a double, and exactly one of the gaps
$j-1$ and $j$ of $D'$ is a double, of color $c$. This is (b), with $P=j-1$ if $c_j$ has color $c$, and $P=j$ otherwise.
\item If both $c_j$ and $c_{j+1}$ have color $c$, then gap $j$ of $D$ and the gaps $j-1$ and $j$ of $D'$ are doubles of color
$c$. This is (b) with $P=j-1$.
\end{itemize}
In (b) the deck $D'$ has as many doubles of each color as $D$, so it is in tier $k$.
\end{proof}

\section{Proof of the theorem}\label{sec:proof}

Let the process start with a deck $D$ in tier $K\ge1$. For $K=0$ there is nothing to show. We call an r-move a \emph{success} if
it leads to the next lower tier. By Lemma~\ref{lem:r} an r-move in tier $k$ is a success with probability $k/(2n)$, whatever
happened before \cite[Theorem 4.2]{LR}. In a tier $k\ge1$ there are at most $2n-1$ d-moves in a row, because the numbers of all
doubles fall in each of them. So the process passes through the tiers $K,K-1,\dots,1$ and reaches tier $0$ with
probability $1$.

For $1\le k\le K$ let $r_k$ and $d_k$ be the numbers of r-moves and of d-moves that start in tier $k$. The last one of
these r-moves is the success. So $r_1,\dots,r_K$ are independent, $r_k$ has the geometric distribution with success
probability $k/(2n)$, and $\EE r_k=2n/k$. Let $W_k$ be the sum of the places $j$ of these $r_k$ moves. The place of the
$i$-th r-move in tier $k$ is independent of everything that happened before this move, and in particular of the event
$r_k\ge i$ that the move takes place. Therefore
\begin{equation}\label{eq:EW}
  \EE W_k=\sum_{i\ge1}\PP(r_k\ge i)\,\frac{2n+1}2=\frac{2n+1}2\,\EE r_k=\frac{n(2n+1)}k .
\end{equation}
Finally, let $s_k$ be the value of $s$ when the process enters tier $k$. So $s_K=s(D)$ and $s_0=0$.

\begin{lemma}\label{lem:tier}
For $1\le k\le K$ we have
\begin{equation}\label{eq:tier}
  s_k-s_{k-1}+W_k-2k\,r_k-4n\;\le\;2k\,d_k\;\le\;s_k-s_{k-1}+W_k .
\end{equation}
\end{lemma}

\begin{proof}
We add up all changes of $s$ from the moment when the process enters tier $k$ to the moment when it enters tier $k-1$. By
Lemma~\ref{lem:d} every d-move contributes $-2k$. By Lemma~\ref{lem:r} an r-move that stays in tier $k$ contributes $P-e$,
which is at most $j$ and at least $j-1-(2k-1)=j-2k$. The success contributes $-e-j=j-(e+2j)$, which is at most $j$ and at
least $j-2k-4n$, since $e\le2k-1$ and $j\le2n-1$. So $s_{k-1}-s_k$, the sum of all changes, lies between
$-2k\,d_k+W_k-2k\,r_k-4n$ and $-2k\,d_k+W_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $T=\sum_{k=1}^K(r_k+d_k)$ be the number of moves until the colors alternate, so $\lambda_D=\EE T$. We divide
\eqref{eq:tier} by $2k$, add $r_k$, and take the sum over all $k$. With
\begin{equation}\label{eq:A}
  A=\sum_{k=1}^K\frac{s_k-s_{k-1}}{2k}=\frac{s_K}{2K}+\sum_{k=1}^{K-1}\frac{s_k}{2k(k+1)}
\end{equation}
this gives $A+\sum_k\frac{W_k}{2k}-2nH_K\le T\le A+\sum_k\frac{W_k}{2k}+\sum_kr_k$. The second form of $A$ is a summation by
parts, which uses $s_0=0$. Since $0\le s_k\le2k(2n-1)$, its first term lies between $0$ and $2n-1$, and the term for $k$ lies
between $0$ and $\frac{2n-1}{k+1}$. So $0\le A\le2nH_K$, and we get
\begin{equation}\label{eq:T}
  \sum_{k=1}^K\frac{W_k}{2k}-2nH_K\;\le\;T\;\le\;\sum_{k=1}^K\frac{W_k}{2k}+2nH_K+\sum_{k=1}^Kr_k .
\end{equation}
Now we take expectations. By \eqref{eq:EW} the expectation of $\frac{W_k}{2k}$ is $(n^2+\frac n2)\frac1{k^2}$, and the
expectation of $\sum_kr_k$ is $2nH_K$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:max}]
Since $\Hh_K<\frac{\pi^2}6$ and $K\le n-1$, all values of $\lambda_D$ are at most $\frac{\pi^2}6n^2+O(n\log n)$. For the lower
bounds we use $\frac{\pi^2}6-\Hh_K=\sum_{i>K}\frac1{i^2}\le\frac2{K+1}$. For $K=0$ this says $\frac{\pi^2}6\le2$, and for $K\ge1$
the sum is less than $\sum_{i>K}\frac1{i(i-1)}=\frac1K$. For the deck $0^n1^n$ in tier $n-1$ Theorem~\ref{thm:main} gives
$\lambda_D\ge(n^2+\frac n2)(\frac{\pi^2}6-\frac2n)-2nH_{n-1}$.

For the average it is enough to consider the decks with a red top card. There are $\binom{n-1}k\binom nk$ of them in tier $k$
\cite[Proposition 2.6]{LR}, and $\binom{2n-1}n$ altogether. Since $\frac1{k+1}\binom{n-1}k=\frac1n\binom n{k+1}$, the average
of $\frac1{K+1}$ over all decks is
\[
  \frac1{n\binom{2n-1}n}\sum_{k=0}^{n-1}\binom n{k+1}\binom n{n-k}=\frac{\binom{2n}{n+1}}{n\binom{2n-1}n}=\frac2{n+1}.
\]
So the average of $\Hh_K$ is at least $\frac{\pi^2}6-\frac4{n+1}$, and the average of $\lambda_D$ is at least
$(n^2+\frac n2)(\frac{\pi^2}6-\frac4{n+1})-2nH_{n-1}$.
\end{proof}

\section{The distribution of the number of moves}\label{sec:law}

\begin{theorem}\label{thm:law}
Let $X_1,X_2,\dots$ be independent exponential random variables with mean $1$. For every $n\ge2$ let $D_n$ be a deck with $n$
red and $n$ black cards in a tier $K_n\ge1$, and let $T_n$ be the number of moves from $D_n$ until the colors alternate. If
$K_n\to K\in\{1,2,\dots\}\cup\{\infty\}$, then $T_n/n^2$ converges in distribution to $\sum_{k=1}^KX_k/k^2$, and its variance
converges to $\sum_{k=1}^K1/k^4$.
\end{theorem}

For $K=\infty$, for example for the decks $0^n1^n$, the limit has mean $\frac{\pi^2}6$, variance
$\frac{\pi^4}{90}=1.0823\dots$, and the distribution function $1+2\sum_{m\ge1}(-1)^me^{-m^2x}$ for $x>0$. This is the law of
$2Y^2$ if $Y$ has the limit distribution of the Kolmogorov-Smirnov statistic, see \cite[Section 4]{BPY}.

\begin{proof}
We use the notation of Section~\ref{sec:proof} for $D=D_n$ and $T=T_n$. A place $j$ has the mean $\mu=n+\frac12$ and the
variance $\frac{4n^2-1}{12}<\frac{n^2}3$. We number the r-moves of all tiers together in the order of time. Let $j_i$ be the
place of the $i$-th one and $\kappa_i$ its tier, let $R=\sum_kr_k$ be their number, and let
$M=\sum_{i=1}^R\frac{j_i-\mu}{2\kappa_i}$. Then $\sum_k\frac{W_k}{2k}=\mu\sum_k\frac{r_k}{2k}+M$. Whether the $i$-th r-move takes
place, and in which tier, is decided before $j_i$ is chosen. So the terms of $M$ have mean $0$ and are pairwise uncorrelated,
and
\[
  \EE M^2=\frac{4n^2-1}{12}\sum_{k=1}^K\frac{\EE r_k}{4k^2}<\frac{n^3}6\sum_{k=1}^K\frac1{k^3}<\frac{n^3}4 .
\]
Since $\mu\frac{r_k}{2k}$ and $\frac n2\cdot\frac{r_k}k$ differ by less than $r_k$, \eqref{eq:T} gives
$|T-\frac n2\sum_k\frac{r_k}k|\le|M|+2nH_K+2R$. The mean of $R$ is $2nH_K$, and its variance is at most
$\sum_k(\frac{2n}k)^2<8n^2$. So the second moment of $T-\frac n2\sum_k\frac{r_k}k$ is $O(n^3)$, uniformly in $D$. Hence
$T_n/n^2-Y_n$ converges to $0$ in mean square, where
\[
  Y_n=\sum_{k=1}^{K_n}\frac1{k^2}\cdot\frac{k\,r_k}{2n} .
\]
The variables $r_k$ are independent. For fixed $k$ and $n\to\infty$ we have $\PP(\frac{k\,r_k}{2n}>x)\to e^{-x}$ for all
$x\ge0$, so $\frac{k\,r_k}{2n}$ converges in distribution to $X_k$. The terms of $Y_n$ with $k>m$ have together a mean of at
most $\sum_{k>m}\frac1{k^2}<\frac1m$. Hence $Y_n$ converges in distribution to $\sum_{k=1}^KX_k/k^2$, and so does $T_n/n^2$.
The variance of $Y_n$ is $\sum_{k=1}^{K_n}\frac1{k^4}(1-\frac k{2n})$. It converges to $\sum_{k=1}^K\frac1{k^4}$, and the
variance of $T_n/n^2$ has the same limit.
\end{proof}

\section{Decks with more black than red cards}\label{sec:unbalanced}

Now let the deck have $m\ge1$ red and $m+a$ black cards with $a\ge0$. The moves are the same as before, with $N=2m+a$ in place
of $2n$. A deck in tier $k$, that is, with $k$ red doubles, has $k+a$ black doubles. In tier $0$ no two red cards are
neighbors on the circle, and the process never leaves this tier. Let $\lambda_D$ now be the expected number of moves until
tier $0$ is reached. Lewis and Rai asked for bounds for it \cite[Section 6.3]{LR}.

\begin{theorem}\label{thm:unbalanced}
Let $D$ be a deck in tier $K$ with $m$ red and $m+a$ black cards, and let $N=2m+a$. Then
\[
  \Bigl|\,\lambda_D-\frac{N(N+1)}4\sum_{k=1}^K\frac1{k(k+a)}\,\Bigr|\le2NH_K .
\]
\end{theorem}

If $a\ge1$ is fixed and $m\to\infty$, then the largest value of $\lambda_D$ is $\frac{H_a}am^2+O(m\log m)$, because
$\sum_{k\ge1}\frac1{k(k+a)}=\frac{H_a}a$. So a single additional black card lowers the constant from $\frac{\pi^2}6$ to $1$.

\begin{proof}
We follow Section~\ref{sec:proof} and count the two colors separately. For tier $k$ let $k_0=k$ and $k_1=k+a$ be the numbers of
red and of black doubles, let $d_k$ be the number of d-moves, let $r_k^c$ for $c\in\{0,1\}$ be the number of r-moves whose top
card has color $c$, let $W_k^c$ be the sum of their places, and let $r_k=r_k^0+r_k^1$. Let $s_k^c$ be the sum of the numbers of
all doubles of color $c$ when the process enters tier $k$. Lemmas~\ref{lem:d} and~\ref{lem:r} hold for these decks with the
same proofs, also for each color separately. So a d-move lowers the sum for the color $c$ by $k_c$. An r-move with the place
$j$ changes it by at most $j$ and at least $j-k_c$ if the top card has color $c$, and by at most $0$ and at least $-k_c$ if
not. Only the success can lower it further, by at most $N$. As in Lemma~\ref{lem:tier} we get
\begin{equation}\label{eq:tierc}
  s_k^c-s_{k-1}^c+W_k^c-k_cr_k-N\;\le\;k_cd_k\;\le\;s_k^c-s_{k-1}^c+W_k^c\qquad(c=0,1).
\end{equation}
We divide this by $2k_c$, take the sum over $c$, add $r_k$, and take the sum over $k$. Since
$\frac N{2k_0}+\frac N{2k_1}\le\frac Nk$, the number $T$ of all moves satisfies
\[
  A+\sum_{k,c}\frac{W_k^c}{2k_c}-NH_K\;\le\;T\;\le\;A+\sum_{k,c}\frac{W_k^c}{2k_c}+\sum_kr_k\qquad\text{with}\qquad
  A=\sum_{k,c}\frac{s_k^c-s_{k-1}^c}{2k_c}.
\]
The color of the top card is known before the place is chosen, so $\EE W_k^c=\frac{N+1}2\EE r_k^c$ as in \eqref{eq:EW}. An
r-move whose top card has color $c$ is a success with probability $k_{1-c}/N$, and there is exactly one success in tier $k$.
Hence $k_1\EE r_k^0+k_0\EE r_k^1=N$, and
\[
  \EE\sum_c\frac{W_k^c}{2k_c}=\frac{N+1}{4k_0k_1}\bigl(k_1\EE r_k^0+k_0\EE r_k^1\bigr)=\frac{N(N+1)}{4k(k+a)} .
\]
Moreover $\EE r_k\le\frac Nk$, because $k_1\ge k_0=k$. So it is enough to show that $-NH_K\le A\le NH_K$. We sum by parts as in
\eqref{eq:A} and use $0\le s_k^c\le k_c(N-1)$. The part of $A$ with $c=0$ lies between $0$ and $\frac N2H_K$. The part with
$c=1$ has the additional term $-\frac{s_0^1}{2(a+1)}$, because there are $a$ black doubles in tier $0$. This term lies between
$-\frac N2$ and $0$, and the rest again lies between $0$ and $\frac N2H_K$.
\end{proof}

\section{Programs}\label{sec:programs}

The proofs do not use the two ancillary Python programs, which need no packages and less than a minute each. The program
\file{verify.py} computes $\lambda_D$ without rounding for all decks with $n\le6$ and, for $a\ge1$, with at most $11$ cards, and
compares it with Theorems~\ref{thm:main} and~\ref{thm:unbalanced}. It also checks Lemmas~\ref{lem:d} and~\ref{lem:r} for all
decks with at most $12$ cards. The program \file{second\_check.py} shares no code with it. It finds $\lambda_D$ for $n\le8$ by
iteration, and it carries out the process with up to $200$ cards and tests \eqref{eq:tier}, \eqref{eq:T} and \eqref{eq:tierc} in
every run.

Three of the exact values for $n\le5$ in Table 1 of the preprint of \cite{LR} differ from ours. All others agree. For $n=3$ the
smallest value in tier $2$ is $\frac{113}7$ and not $\frac{95}7$, since the deck $000111$ with $\lambda_D=\frac{120}7$ goes to the
deck $001110$ in one d-move. This slip is also in the published version. For $n=4$ and $n=5$ the largest value in the highest
tier is not the one of $0^n1^n$, but the larger one that the same table gives for $01111000$ and $0011111000$. This remark
concerns only the preprint: the published table gives the largest values separately for decks whose first move is an r-move and
for decks whose first move is a d-move.

\section{Questions}\label{sec:questions}

\emph{The second term.} We expect that $\lambda_D=n^2\Hh_K+\frac23nH_K+O(n)$ for all decks. A double that was put at a random
place and moves towards the cut has on average the number $\frac23n$. So $s_k$ should be about $\frac43kn$, and $\EE A$ in the
proof of Theorem~\ref{thm:main} about $\frac23nH_K$. The other terms of the order $nH_K$ seem to cancel if one takes exact
expectations in Lemma~\ref{lem:r}. For $0^n1^n$ with $n=5,25,50,100$ the simulations in \file{second\_check.py} give differences
$\lambda_D-n^2\Hh_K-\frac23nH_K$ between $1.1n$ and $1.6n$. A proof may be possible with $s^2$ and the sum of the squares of
the numbers of all doubles in place of $s$.

\emph{The worst deck.} For $2\le n\le8$ the largest value of $\lambda_D$ belongs to a deck $0^i1^n0^{n-i}$, with
$i=2,1,1,2,2,3,4$ (for $n=3$ also with $i=3$, since $011100$ and $000111$ both have $\lambda_D=\frac{120}7$). Is this so for all $n$, and does $i/n$ converge to $\frac12$?

\subsection*{Acknowledgments}
The author thanks Joel Brewster Lewis for sending the published version of \cite{LR}.
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{9}
\raggedright

\bibitem{BPY}
P. Biane, J. Pitman, and M. Yor, Probability laws related to the Jacobi theta and Riemann zeta functions, and Brownian
excursions, \emph{Bull. Amer. Math. Soc. (N.S.)} \textbf{38} (2001), 435-465.
\href{https://arxiv.org/abs/math/9912170}{arXiv:math/9912170}.

\bibitem{LR}
J. B. Lewis and M. Rai, An absorbing version of the top-to-random shuffle, \emph{Involve} \textbf{17} (2024), no. 4, 603-632,
\href{https://doi.org/10.2140/involve.2024.17.603}{doi:10.2140/involve.2024.17.603}. Preprint, June 2022:
\emph{A random card shuffling process}, \href{https://arxiv.org/abs/2206.04614}{arXiv:2206.04614}.

\end{thebibliography}
\end{document}